\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Likelihood orders for random transpositions and random involutions}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sep}{\operatorname{sep}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\file}[1]{\texttt{#1}}

\title{Likelihood orders for random transpositions and random involutions}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{60J10, 05E05, 20C30, 60B15}
\keywords{random transpositions, likelihood order, cycle lexicographic order, least likely elements, involution walk,
symmetric functions, dominance order}

\begin{document}

\begin{abstract}
After $t$ steps of a random walk on the symmetric group $S_n$, which permutations are more likely than others? We answer
several questions of Bernstein, some of them asked with Isaacs and Diaconis. For the random transposition walk that rests
with probability $p\ge1/2$ in every step, joining two cycles of a permutation never makes it more likely, at any time.
Bernstein conjectured this for sufficiently lazy walks. We derive it from a known theorem, due to White for $p=1/2$ and to
V\'azquez Velasco for $p\ge1/2$, by which the law of the walk is a mixture of uniform distributions on Young subgroups. For
the walk that never rests we show the same for permutations of equal sign, at all times $t\ge n^{3/2}$, and at all times if
$n\le30$. In these cases the $n$-cycles are the least likely permutations of their sign. The cycle lexicographic order,
which was conjectured to hold from time $n-2$ on, fails at time $n-2$ for every $n\ge8$. If the walk rests with the
traditional probability $1/n$, then for $n\ge4$ the $n$-cycles are not least likely at time $n-1$. For the walk generated by
random involutions, two conjectures of Bernstein on the likelihood order and on the separation distance are false at time
$2$ for every even $n\ge4$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The walk}

Let $n\ge2$, $N=\binom n2$ and $0\le p<1$. The \emph{transposition walk} with holding probability $p$ starts at the
identity of the symmetric group $S_n$. In every step it stays where it is with probability $p$, and otherwise the current
permutation is multiplied by one of the $N$ transpositions, chosen uniformly at random: two random cards of a deck of $n$
cards change places. The probability $P_t(\sigma)$ of the permutation $\sigma$ after $t$ steps depends only on the \emph{cycle
type} of $\sigma$, the list of the lengths of its cycles, which we write as a partition of $n$. The traditional choice is
$p=1/n$: each hand takes a random card, and nothing happens if it is the same one \cite{DS}. For $0<p<1$ all permutations are
equally likely in the long run. We ask which ones are ahead and which ones are behind on the way there, see
Table~\ref{tab:four}.

\begin{table}[ht]
\centering
\begin{tabular}{cccccc}
\toprule
 & identity & $(2,1,1)$ & $(3,1)$ & $(2,2)$ & $(4)$\\
\midrule
$t=1$ & $12$ & $2$ & $0$ & $0$ & $0$\\
$t=2$ & $7$ & $2$ & $1/2$ & $1/3$ & $0$\\
$t=3$ & $9/2$ & $16/9$ & $3/4$ & $1/2$ & $2/9$\\
\bottomrule
\end{tabular}
\medskip
\caption{The numbers $24P_t(\sigma)$ for $n=4$ and $p=1/2$. In the long run all of them tend to $1$.}\label{tab:four}
\end{table}

We write $\sigma\succeq\tau$ if the cycle type of $\tau$ arises from that of $\sigma$ by joining cycles. The \emph{cycle
lexicographic order} is finer: if $i$ is the smallest length for which $\sigma$ and $\tau$ have different numbers of
$i$-cycles, then the one with more $i$-cycles stands higher. So more fixed points come first, then more $2$-cycles, and so on.
The $n$-cycles are the lowest permutations in both orders. We say that one of these orders \emph{holds} at time $t$ if a
permutation that stands higher is never less likely at time $t$. For $p=0$ the walk is at time $t$ always at a permutation of
sign $(-1)^t$, and then we compare only permutations of this sign. The \emph{separation distance} from the uniform
distribution is $\sep(t)=\max_\sigma(1-n!\,P_t(\sigma))$. It is attained at the least likely permutations.

\subsection{The questions}

Bernstein \cite{Bthesis,Blik} studied such likelihood orders. For $p=0$ and for fixed $p>1/2$ the cycle lexicographic order
holds at all times $t\ge Cn^2$ \cite[Theorem 4]{Blik}. The following was asked or conjectured about the time before.

(Q1) Isaacs and Diaconis conjectured for the lazy transposition walk that `the $n$-cycles are always the least likely
elements' \cite[Introduction]{Barxiv}. In \cite[page 25]{Bthesis} this is called a conjecture of Bernstein, Isaacs and
Diaconis. For $p=0$ the question is open according to \cite[page 3]{Blik}. Teyssier \cite[Question 5.2]{Teyssier} asks the same
for the walk in continuous time.

(Q2) Bernstein conjectured that the order $\succeq$, called the generator poset in \cite{Bthesis}, holds at all times if the
walk is sufficiently lazy, and at all even times if $p=0$ \cite[Conjecture 3]{Bthesis}. For lazy walks this contains (Q1),
because $\sigma\succeq\tau$ for all $\sigma$ if $\tau$ is an $n$-cycle.

(Q3) For $p=0$ the cycle lexicographic order was conjectured to hold at all times $t\ge n-2$ \cite[page 5]{Bthesis}, and in
\cite[page 3]{Blik} this is called open. Before time $n-2$ permutations of type $(n-1,1)$ cannot be reached.

\subsection{What was known}

White \cite{White} found a strong stationary time for $p=1/2$. The construction shows more: at every time the law of the walk is a
mixture of uniform distributions on Young subgroups. On 22 December 2026 V\'azquez Velasco \cite{VV} published a proof of this
mixture theorem for all $p\ge1/2$ and for continuous time, and derived from it that the $n$-cycles are least likely at all times
and that $\sep(t)$ is the probability that a certain coupon collector is not finished. This answers (Q1) for $p\ge1/2$ and
Teyssier's question, and nothing of it is claimed as new here. The cases $p=1/n$ and $p=0$ are not covered there. We need the
mixture theorem, and Section~\ref{sec:mixture} contains a short proof with symmetric functions. The limit of the separation
distance for $p=1/n$ is due to Francis and Nestoridi \cite{FN}. Zixuan He \cite{He} gave a complete proof of this limit in a preprint
of 14 December 2026, also for continuous time.

A theorem of the same kind is known for other walks. Take a walk on a Coxeter group that starts at the identity and whose steps are
the Coxeter generators and the identity, where the identity is at least as likely as every generator. White
\cite[Theorems~1 and~21]{White16} proved in 2016 that at every time an element is at least as likely as all elements above it in the
weak Bruhat order. In $S_n$ the Coxeter generators are the transpositions of neighboring cards. Theorem~\ref{thm:lazy} below is about
all transpositions and about joining cycles, so neither of the two theorems contains the other.

\subsection{Results}

\begin{theorem}\label{thm:lazy}
Let $1/2\le p<1$. If $\sigma\succeq\tau$, then $P_t(\sigma)\ge P_t(\tau)$ for all $t\ge0$. The same is true in continuous time.
\end{theorem}

So the first half of (Q2) is true, and it is enough that the walk rests with probability $1/2$.

\begin{theorem}\label{thm:zero}
Let $p=0$, and let $\sigma\succeq\tau$ be permutations of sign $(-1)^t$.
\begin{enumerate}
\item[(a)] If $t\ge n^{3/2}$, then $P_t(\sigma)\ge P_t(\tau)$.
\item[(b)] If $n\le30$, then $P_t(\sigma)\ge P_t(\tau)$ for all $t\ge0$.
\end{enumerate}
In particular, in these cases the $n$-cycles are least likely among the permutations of their sign, at all times $t$ with the
parity of $n-1$.
\end{theorem}

Part (b) rests on a computation with whole numbers. For $n\ge31$ and $t<n^{3/2}$ the second half of (Q2), and (Q1) for $p=0$,
remain open.

\begin{theorem}\label{thm:cyclelex}
Let $p=0$, $n\ge8$ and $t=n-2$. Then a permutation with cycles of the lengths $n-1$ and $1$ is strictly less likely than a
permutation with cycles of the lengths $n-6$, $2$, $2$ and $2$, although it stands higher in the cycle lexicographic order.
\end{theorem}

So the answer to (Q3) is negative for every $n\ge8$. For $n=8$ the numbers are small: of the $28^6$ sequences of six
transpositions $7^5=16807$ have a given product of type $(7,1)$, and $17760$ have a given product of type $(2,2,2,2)$.

\begin{theorem}\label{thm:traditional}
Let $p=1/n$ and $n\ge4$. At time $n-1$ a permutation with two cycles of the lengths $\lceil n/2\rceil$ and $\lfloor n/2\rfloor$ is
strictly less likely than an $n$-cycle.
\end{theorem}

So in (Q1) and (Q2) the traditional laziness is not enough, for odd $n$ even at even times. At large times this was known, see
Section~\ref{sec:small}. The result on random involutions is Theorem~\ref{thm:involution}.

\section{Mixtures over Young subgroups}\label{sec:mixture}

For a partition $\mu=(m_1,\dots,m_l)$ of $n$ let $U_\mu$ be the following distribution on $S_n$: divide $\{1,\dots,n\}$ uniformly at
random into labeled blocks of the sizes $m_1,\dots,m_l$, and then permute the elements of every block uniformly at random. This
is the average of the uniform distributions on the conjugates of the Young subgroup $S_{m_1}\times\dots\times S_{m_l}$. There are
$n!/(m_1!\cdots m_l!)$ ways to choose the blocks, and $\sigma$ can occur only if every block is a union of cycles of $\sigma$. So
\begin{equation}\label{eq:ways}
  n!\,U_\mu(\sigma)=\text{number of ways to put the cycles of $\sigma$ into $l$ boxes},
\end{equation}
where the lengths of the cycles in the $i$th box have the sum $m_i$ for every $i$.

\begin{lemma}\label{lem:young}
If $\sigma\succeq\tau$, then $U_\mu(\sigma)\ge U_\mu(\tau)$ for every $\mu$. If $\gamma$ is an $n$-cycle, then $U_\mu(\gamma)=0$ for
$\mu\ne(n)$, and $U_{(n)}(\sigma)=1/n!$ for all $\sigma$.
\end{lemma}

\begin{proof}
We may assume that $\tau$ arises from $\sigma$ by joining two cycles $C$ and $C'$. From every way to put the cycles of $\tau$ into
the boxes we get a way for $\sigma$ if we put $C$ and $C'$ into the box of the joined cycle, and different ways for $\tau$ give
different ways for $\sigma$. The other statements are clear from \eqref{eq:ways}.
\end{proof}

Let $p_k$, $h_k$, $e_k$ and $s_\lambda$ be the power sums, the complete and the elementary symmetric functions and the Schur
functions \cite{Macdonald}. Let $p_\sigma$ be the product of the $p_k$ over the lengths $k$ of the cycles of $\sigma$, and let
$h_\mu=h_{m_1}\cdots h_{m_l}$. To a function $f$ on $S_n$ that depends only on the cycle type we assign
$\ch f=\sum_\sigma f(\sigma)p_\sigma$. This map is injective. Since $h_m=\frac1{m!}\sum_{\sigma\in S_m}p_\sigma$, we have
$\ch U_\mu=h_\mu$, and the unit mass at the identity is mapped to $h_1^n$.

Let $(Tf)(\sigma)=\sum_\rho f(\sigma\rho)$, where $\rho$ runs through the transpositions, and let $D$ be the operator on the symmetric
functions of degree $n$ with $D\ch f=\ch Tf$. Then
\begin{equation}\label{eq:law}
  \ch P_t=\Bigl(p+\frac{1-p}ND\Bigr)^th_1^n .
\end{equation}
We need three known facts. First, $Ds_\lambda=c(\lambda)s_\lambda$, where
$c(\lambda)=\sum_{i\ge1}\bigl(\binom{\lambda_i}2-(i-1)\lambda_i\bigr)$ is the sum of the contents of
$\lambda=(\lambda_1\ge\lambda_2\ge\cdots)$ \cite{DS}. Second, $c(\lambda')=-c(\lambda)$ for the conjugate partition, and $c(\nu)>c(\lambda)$ if
$\nu$ is strictly larger than $\lambda$ in the dominance order. Third, $D$ is a differential operator of second order in
$p_1,p_2,\dots$ without a constant term, the cut and join operator \cite{Goulden}. So with $J(f,g)=D(fg)-D(f)g-fD(g)$ we have
\begin{equation}\label{eq:second}
  D(f_1\cdots f_l)=\sum_iD(f_i)\prod_{k\ne i}f_k+\sum_{i<j}J(f_i,f_j)\prod_{k\ne i,j}f_k .
\end{equation}

\begin{lemma}\label{lem:rule}
For $m\ge k\ge1$ we have, with $h_0=1$,
\begin{equation}\label{eq:J}
  J(h_m,h_k)=-k\,h_mh_k+\sum_{j=0}^{k-1}(m+k-2j)\,h_{m+k-j}h_j .
\end{equation}
Hence for every partition $\mu$ of $n$
\begin{equation}\label{eq:rule}
  Dh_\mu=c(\mu)\,h_\mu+\sum_\nu a(\mu,\nu)\,h_\nu\qquad\text{with $a(\mu,\nu)>0$},
\end{equation}
where $\nu$ runs through the partitions that arise from $\mu$ if two parts $m\ge k$ are replaced by $m+k-j$ and $j$ with
$0\le j<k$. All these $\nu$ are strictly larger than $\mu$ in the dominance order. The sum of all coefficients on the right side
is $N$.
\end{lemma}

\begin{proof}
Let $r=m+k$, $A_j=h_{r-j}h_j$ and $c_j=c(r-j,j)=\binom{r-j}2+\binom j2-j$. By the rule of Jacobi and Trudi
$s_{(r-j,j)}=A_j-A_{j-1}$, where $A_{-1}=0$, and so $h_mh_k=A_k=\sum_{j=0}^ks_{(r-j,j)}$. Since $c_j-c_{j+1}=r-2j$, we get
\[
  D(h_mh_k)=\sum_{j=0}^kc_j(A_j-A_{j-1})=c_kA_k+\sum_{j=0}^{k-1}(r-2j)A_j .
\]
Now $h_m=s_{(m)}$ gives $Dh_m=\binom m2h_m$, and $c_k-\binom m2-\binom k2=-k$. This proves \eqref{eq:J}. By \eqref{eq:second} the
coefficient of $h_\mu$ in $Dh_\mu$ is $\sum_i\binom{m_i}2-\sum_{i<j}\min(m_i,m_j)$, and this is $c(\mu)$, because for
$m_1\ge m_2\ge\cdots$ the second sum is $\sum_i(i-1)m_i$. All other coefficients come from the sums in \eqref{eq:J}. For the last
statement put all $p_k$ equal to $1$. Then all $h_\nu$ become $1$, and $\sum_\sigma(Tf)(\sigma)=N\sum_\sigma f(\sigma)$.
\end{proof}

\begin{theorem}[White \cite{White} for $p=1/2$, V\'azquez Velasco \cite{VV}]\label{thm:mixture}
Let $1/2\le p<1$. For every $t$ there are numbers $w_\mu(t)\ge0$ with the sum $1$ such that $P_t=\sum_\mu w_\mu(t)U_\mu$. The same
is true in continuous time.
\end{theorem}

\begin{proof}
The operator in \eqref{eq:law} is $\frac{1-p}N(q+D)$ with $q=pN/(1-p)\ge N$. The smallest diagonal entry in \eqref{eq:rule} is
$c(1,\dots,1)=-N$. So with respect to the $h_\mu$ all entries of the operator are nonnegative, and by Lemma~\ref{lem:rule} its
coefficients on every $h_\mu$ have the sum $1$. Apply it $t$ times to $h_1^n$. If the transpositions come at the times of a Poisson
process of rate $1$, then the operator is $e^{t(D/N-1)}=e^{-2t}e^{(t/N)(N+D)}$, and again all entries are nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lazy}]
Combine Theorem~\ref{thm:mixture} with Lemma~\ref{lem:young}.
\end{proof}

\subsection*{The separation distance}
For $p\ge1/2$ the following is also proved in \cite{VV}. If $\gamma$ is an $n$-cycle, then
$n!P_t(\gamma)=w_{(n)}(t)\le n!P_t(\sigma)$ for all $\sigma$ by Lemma~\ref{lem:young}, and so $\sep(t)=1-w_{(n)}(t)$. The terms with $j=0$ in
\eqref{eq:J} join two blocks, and if there are $l$ blocks, their coefficients have the sum $\sum_{i<j}(m_i+m_j)=(l-1)n$. The other
terms do not change the number of blocks. So $l-1$ decreases by one with probability $2(1-p)(l-1)/(n-1)$ in a step. This is
how the number of missing coupons behaves for a collector of $n-1$ coupons who gets a random coupon with probability $2(1-p)$ in
every step, and $\sep(t)$ is the probability that this collector is not finished. By inclusion and exclusion
\begin{equation}\label{eq:ncycle}
  n!\,P_t(\gamma)=\sum_{j=0}^{n-1}(-1)^j\binom{n-1}j\Bigl(1-\frac{2(1-p)j}{n-1}\Bigr)^t .
\end{equation}
Both sides are polynomials in $p$, so \eqref{eq:ncycle} is true for all $p$.

For $p=1/2$ White divides the cards at every time into random blocks such that the cards of every block are in uniformly random
order, and the strong stationary time $T$ is the first time with only one block. Hence $P_t(\gamma)=P(T\le t)/n!$, and
$\sep(t)=P(T>t)$ for all $t$. So this time is as short as possible, although the introduction of \cite{FN} says that it is not
optimal.

\section{The walk without holding}\label{sec:zero}

Let $p=0$, and let $N_t(\sigma)=N^tP_t(\sigma)$ be the number of $t$-tuples of transpositions with product $\sigma$. The operator $D$
has negative diagonal entries $c(\mu)$, so the argument of the last section does not work. The way out is to use only the half
of the spectrum where $c$ is positive. Let $f^\lambda$ be the number of standard Young tableaux of shape $\lambda$, so that
$h_1^n=\sum_\lambda f^\lambda s_\lambda$, and let
\[
  S_t=\sum_{\lambda:\,c(\lambda)>0}f^\lambda c(\lambda)^t\,s_\lambda=\sum_\nu C_t(\nu)\,h_\nu\qquad(t\ge0).
\]

\begin{lemma}\label{lem:half}
\begin{enumerate}
\item[(a)] If $C_t(\nu)\ne0$, then $c(\nu)>0$. If $C_t(\nu)\ge0$ for all $\nu$ and one time $t=t_0$, then also for all $t\ge t_0$.
\item[(b)] Let $t\ge1$ and $C_t(\nu)\ge0$ for all $\nu$, and let $\sigma\succeq\tau$ be permutations of sign $(-1)^t$. Then
$N_t(\sigma)\ge N_t(\tau)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the rule of Jacobi and Trudi $s_\lambda$ is a linear combination of functions $h_\nu$ such that $\nu$ is equal to $\lambda$ or
larger in the dominance order. Then $c(\nu)\ge c(\lambda)>0$. By Lemma~\ref{lem:rule} the operator $D$ maps the span of all $h_\nu$ with
$c(\nu)>0$ to itself, and there all its entries are nonnegative, also on the diagonal. Since $S_{t+1}=DS_t$, the second claim
follows.

(b) Let $\omega$ be the involution with $\omega h_k=e_k$. Then $\omega s_\lambda=s_{\lambda'}$ and $\omega p_\sigma=\sgn(\sigma)p_\sigma$. We have
$f^{\lambda'}=f^\lambda$ and $c(\lambda')=-c(\lambda)$, and for $t\ge1$ the $\lambda$ with $c(\lambda)=0$ do not contribute to the following sum.
Therefore
\[
  \sum_\sigma N_t(\sigma)p_\sigma=D^th_1^n=\sum_\lambda f^\lambda c(\lambda)^ts_\lambda=S_t+(-1)^t\omega S_t
  =\sum_\nu C_t(\nu)\bigl(h_\nu+(-1)^t\omega h_\nu\bigr).
\]
Since $\ch U_\nu=h_\nu$, we get $N_t(\sigma)=2\sum_\nu C_t(\nu)U_\nu(\sigma)$ for all $\sigma$ of sign $(-1)^t$. Now use
Lemma~\ref{lem:young}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zero}(a)]
Let $L_n$ be the largest number $r$ for which there is a chain $\mu_0<\mu_1<\dots<\mu_r$ of partitions of $n$ in the dominance
order. We show that $C_t(\nu)\ge0$ for all $\nu$ if $t\ge L_n-1$.

Let $g(x)=x^t$ for $x>0$ and $g(x)=0$ for $x\le0$, and let $g(D)$ be the operator with $g(D)s_\lambda=g(c(\lambda))s_\lambda$. Then
$S_t=g(D)h_1^n$. By Lemma~\ref{lem:rule} the matrix of $D$ in the $h_\mu$ is triangular with the diagonal entries $c(\mu)$. So by
the formula for functions of triangular matrices \cite[Theorem 4.11]{Higham}
\begin{equation}\label{eq:chains}
  C_t(\nu)=\sum a(\mu_0,\mu_1)\,a(\mu_1,\mu_2)\cdots a(\mu_{r-1},\mu_r)\;g[c(\mu_0),c(\mu_1),\dots,c(\mu_r)],
\end{equation}
where the sum runs over all $r\ge0$ and all chains $(1,\dots,1)=\mu_0<\mu_1<\dots<\mu_r=\nu$. Here $a(\mu,\nu)=0$ if $h_\nu$ does not
occur in \eqref{eq:rule}, and $g[x_0,\dots,x_r]$ is the divided difference of $g$. (For $g(x)=x^s$ this is the expansion of $D^s$,
because then the divided difference is the sum of all monomials of degree $s-r$ in $x_0,\dots,x_r$. Both sides are linear in $g$
and depend only on finitely many values of $g$.) The numbers $c(\mu_0)<c(\mu_1)<\cdots$ are different. For $1\le r\le t+1$ the
derivative of $g$ of order $r-1$ is nondecreasing; for $r=t+1$ this is the function that is $0$ for $x<0$ and $t!$ for $x>0$.
Hence the divided differences of the orders $r\le t+1$ are nonnegative. Since $r\le L_n\le t+1$, all terms in \eqref{eq:chains} are
nonnegative.

Greene and Kleitman \cite{GK} showed that $L_n=\frac{m^3-m}3+mr$ for $n=\frac{m(m+1)}2+r$ with $0\le r\le m$. We have $L_n<n^{3/2}$: for
$r=0$ because $n^{3/2}>m^3/\sqrt8$, and if $r$ increases by one, then $L_n$ increases by $m$ and $n^{3/2}$ by more than
$\frac32\sqrt n>m$. So for $t\ge n^{3/2}$ the claim follows from Lemma~\ref{lem:half}(b).
\end{proof}

The proof gives the bound $t\ge L_n-1$, and $L_n$ is about $0.94\,n^{3/2}$. For $n=30$ this is $t\ge125$, while an $n$-cycle can be
reached at time $29$. This gap is closed by a computation.

\begin{proof}[Proof of Theorem~\ref{thm:zero}(b)]
For $n\le3$ use the bound $t\ge L_n-1$; the case $t=0$ is trivial. For $4\le n\le30$ the program \file{second\_check.py} computes
all $C_t(\nu)$ for $t=n-3$, and they are nonnegative. By Lemma~\ref{lem:half} the claim is true for $t\ge n-3$. For $t\le n-4$ the
program compares the numbers $N_t(\sigma)$ directly.
\end{proof}

A walk with holding probability $p$ is a walk without holding that is observed after a random number of steps. So for $n\le30$ and
$\sigma\succeq\tau$ of equal sign we have $P_t(\sigma)\ge P_t(\tau)$ for all $t$ and all $p$.

\section{The cycle lexicographic order}\label{sec:cyclelex}

For $p=0$ formula \eqref{eq:ncycle} is $n!N_t(\gamma)=\sum_j(-1)^j\binom{n-1}j(N-nj)^t$, that is,
\[
  \sum_{t\ge0}N_t(\gamma)\frac{x^t}{t!}=\frac1{n!}\bigl(e^{nx/2}-e^{-nx/2}\bigr)^{n-1}
  =\frac{n^{n-1}}{n!}\,x^{n-1}\Bigl(1+\frac{(n-1)n^2}{24}\,x^2+\cdots\Bigr).
\]
So an $m$-cycle in $S_m$ is a product of $m-1$ transpositions in $m^{m-2}$ ways, and of $m+1$ transpositions in $(m^2-1)m^{m+1}/24$
ways. We also need a formula of Hurwitz, proved by Goulden and Jackson \cite{GJ}: a permutation in $S_{a+b}$ with two cycles of
the lengths $a$ and $b$ is a product of $a+b$ transpositions that generate a transitive group in
$(a+b-1)!\,\frac{a^a}{(a-1)!}\,\frac{b^b}{(b-1)!}$ ways.

\begin{proof}[Proof of Theorem~\ref{thm:cyclelex}]
Let $\sigma$ have the type $(n-1,1)$. It is a product of $n-2$ transpositions and not of fewer, so these transpositions do not move
the fixed point, and $N_{n-2}(\sigma)=(n-1)^{n-3}$.

Let $\tau$ have the cycle lengths $m,2,2,2$ with $m=n-6\ge2$. The transpositions of an $(n-2)$-tuple with product $\tau$ generate a
group whose orbits are unions of cycles of $\tau$. On an orbit with $s$ points and $k$ cycles at least $s+k-2$ of them act, and
the number has the same parity. If every cycle is an orbit, then this makes $n-4$ transpositions. So with $n-2$ transpositions
either two cycles form an orbit and all orbits have the smallest possible number of transpositions, or every cycle is an
orbit and one of them has two transpositions more than necessary. The transpositions of different orbits can be mixed in
any way. So $N_{n-2}(\tau)/(n-2)!$ is a sum of products of the numbers for the orbits, each divided by the factorial of its
number of transpositions:
\[
  \frac{N_{m+4}(\tau)}{(m+4)!}=3\cdot\frac{4\,m^m}{(m-1)!\,(m+2)}+3\cdot4\cdot\frac{m^{m-2}}{(m-1)!}
  +\frac{(m-1)\,m^m}{24\,(m-1)!}+3\cdot\frac16\cdot\frac{m^{m-2}}{(m-1)!} .
\]
The terms belong to an orbit of the $m$-cycle and a $2$-cycle, an orbit of two $2$-cycles, two more transpositions for the
$m$-cycle, and two more for a $2$-cycle. This gives
\begin{equation}\label{eq:tau}
  N_{n-2}(\tau)=m^{m-1}(m+1)(m+2)(m+3)(m+4)\,B,\qquad B=\frac{12m^2}{m+2}+\frac{25}2+\frac{m^2(m-1)}{24}.
\end{equation}
We compare it with $N_{n-2}(\sigma)=(m+5)^{m+3}$. Since $(1+\frac1m)(1+\frac4m)$ and $(1+\frac2m)(1+\frac3m)$ are larger than
$1+\frac5m$ and $(1+\frac5m)^m<e^5$, we get
\[
  \frac{N_{n-2}(\tau)}{N_{n-2}(\sigma)}=\frac{(1+\frac1m)(1+\frac2m)(1+\frac3m)(1+\frac4m)}{(1+\frac5m)^{m+3}}\,B
  >\frac B{e^5(1+\frac5m)} .
\]
For $m=13$ the right side is larger than $1.1$, and it increases with $m$. For $2\le m\le12$ we use \eqref{eq:tau}: the
quotient is $17760/16807$, $263466/262144$ and $4999680/4782969$ for $n=8$, $9$ and $10$, and at least $9/8$ for $n=11,\dots,18$.
\end{proof}

By an exact computation, the cycle lexicographic order holds for $p=0$ and $n\le7$ at all times $t\ge n-2$. For $n=8,9,\dots,17$
the last times at which it fails are $6,7,9,10,12,14,17,19,22,24$. So for $12\le n\le17$ it fails even at times $t\ge n$, and no
such case was known \cite[page 39]{Bthesis}. For $n=t=12$ the types are $(11,1)$ and $(2,2,2,2,2,2)$.

\section{Small holding probabilities}\label{sec:small}

\begin{proof}[Proof of Theorem~\ref{thm:traditional}]
Let $a=\lceil n/2\rceil$ and $b=\lfloor n/2\rfloor$, let $\sigma$ have the type $(a,b)$, and let $\gamma$ be an $n$-cycle. For $p=1/n$ every
transposition is applied with probability $2/n^2$ in a step. The $n$-cycle needs $n-1$ transpositions, so
$P_{n-1}(\gamma)=n^{n-2}(2/n^2)^{n-1}$. The permutation $\sigma$ has the other sign and needs $n-2$ transpositions. So there is exactly
one step without a transposition, and
\[
  P_{n-1}(\sigma)=(n-1)\,\frac1n\,\binom{n-2}{a-1}a^{a-2}b^{b-2}\Bigl(\frac2{n^2}\Bigr)^{n-2},
\]
because the $a-1$ transpositions for one cycle and the $b-1$ for the other can be mixed in any way. The quotient is
\[
  \frac{P_{n-1}(\sigma)}{P_{n-1}(\gamma)}=\frac{n(n-1)}{2ab}\,Q,\qquad
  Q=\binom{n-2}{a-1}\Bigl(\frac an\Bigr)^{a-1}\Bigl(\frac bn\Bigr)^{b-1}.
\]
If $n$ is even, then $ab=n^2/4$ and $Q=\binom{n-2}{n/2-1}2^{-(n-2)}\le\frac12$, so the quotient is at most $(n-1)/n<1$. If $n$ is odd,
then $4ab=(n-1)(n+1)$ and the quotient is $2nQ/(n+1)$. From $ab/n^2\le\frac14$ and $a/n=(n+1)/(2n)$ we get
\[
  Q=\binom{n-2}{a-1}\Bigl(\frac{ab}{n^2}\Bigr)^{b-1}\frac an\le\binom{n-2}{a-1}2^{-(n-2)}\,\frac{n+1}n\le\frac38\cdot\frac{n+1}n,
\]
because a number of heads in $n-2\ge3$ tosses of a fair coin has at most the probability $\frac38$ if $n$ is odd. So the quotient
is at most $\frac34$. (For large $n$ it is about $\sqrt{8/(\pi n)}$.)
\end{proof}

At large times the situation is simple. Let $p^*_n=\frac{n+2}{5n-2}$ for even $n$ and $p^*_n=\frac{n+3}{5n+3}$ for odd $n$. If
$0<p<p^*_n$, then at all large times $t$ with the parity of $n-1$ an $n$-cycle is more likely than the permutation $\sigma$ in this
proof, because the sign character decides. If $p>p^*_n$, then the $n$-cycles are least likely at all large times. This follows
from Bernstein's comparison of the eigenvalues \cite[Section 3.5.4]{Bthesis}, \cite[Section 5.4]{Blik}. For $n\ge3$ we have
$\frac15<p^*_n\le\frac13$, and $p^*_n$ tends to $\frac15$. So for $0<p<1$ the statements (Q1) and (Q2) can only be true if $p\ge p^*_n$, and by
Theorem~\ref{thm:lazy} they are true for $p\ge\frac12$. For $3\le n\le11$ the program \file{second\_check.py} shows with exact numbers
that the $n$-cycles are least likely at all times if $p=p^*_n$. The same is then true for all $p\ge p^*_n$, because a walk with a
larger holding probability is the same walk, observed after a random number of steps.

\section{The involution walk}\label{sec:involution}

Let $n\ge4$ be even and $0<p<1$. In one step of the \emph{involution walk} we choose one of the $(n-1)!!$ perfect matchings of
$\{1,\dots,n\}$ uniformly at random, drop each of its $n/2$ pairs with probability $p$, independently, and multiply the current
permutation by the transpositions of all pairs that are left. Let $Q_t$ be the law after $t$ steps, beginning at the identity.
Bernstein introduced this walk in \cite{Bthesis,Binv} and showed that for $p\ge1/2$ the cycle lexicographic order holds at all
sufficiently large times.

\begin{conjecture}[Bernstein {\cite[Section 5.6]{Bthesis}, \cite[last section]{Binv}}]\label{conj:inv}
\begin{enumerate}
\item[(a)] For $p\ge1/2$ the cycle lexicographic order holds for $Q_t$ at all times.
\item[(b)] For $p=1/2$ the separation distance of $Q_t$ is
$\displaystyle\sum_{i=1}^{n/2-1}(-1)^{i+1}\binom{n-1}i\Bigl(\binom{n/2-1}i\Big/\binom{n-1}i\Bigr)^t$.
\end{enumerate}
\end{conjecture}

The sum in (b) is $1-n!\,Q_t(\gamma)$ for an $n$-cycle $\gamma$. So (b) says that $n$-cycles are least likely at all times. (In the
sources the first binomial coefficient is $\binom{n-i}i$. This must be a misprint, since for $n=6$ and $t=1$ the sum would be $7/5$.)

\begin{theorem}\label{thm:involution}
Let $n\ge4$ be even. At time $2$ a permutation of type $(n-1,1)$ is strictly less likely than an $n$-cycle if and only if
$p<\frac n{2n-1}$. So for every even $n\ge4$ Conjecture~\ref{conj:inv}(a) is false for $\frac12\le p<\frac n{2n-1}$, and
Conjecture~\ref{conj:inv}(b) is false.
\end{theorem}

\begin{proof}
Let $k=n/2$. A given involution with $s$ cycles of length $2$ belongs to $(n-2s-1)!!$ perfect matchings. So the probability
that one step multiplies by it is $q_s=\frac{(n-2s-1)!!}{(n-1)!!}\,p^{k-s}(1-p)^s$ with $(-1)!!=1$, and $q_{k-1}/q_k=p/(1-p)$. Let $x$ and
$y$ be involutions or the identity with $xy=\sigma$. Then $x\sigma x=yx=\sigma^{-1}$ and $y\sigma y=yx=\sigma^{-1}$.

First let $\sigma=\gamma$ be an $n$-cycle. We put the $n$ points on the corners of a regular $n$-gon such that $\gamma$ is the rotation by
one corner. The permutations $x$ with $x\gamma x^{-1}=\gamma^{-1}$ are the $n$ reflections of the $n$-gon, and if $x$ is a reflection, then
so is $y=x\gamma$. So there are exactly $n$ pairs $(x,y)$ with $xy=\gamma$. Since $n$ is even, a reflection has no fixed corner and $k$
cycles of length $2$, or two fixed corners and $k-1$ cycles of length $2$. The sign of $\gamma$ is $-1$, so $x$ and $y$ are of
different kinds. Therefore $Q_2(\gamma)=n\,q_k\,q_{k-1}$.

Now let $\sigma$ have the type $(n-1,1)$ with the fixed point $z$. From $x\sigma x=\sigma^{-1}$ we see that $x$ maps $z$ to a fixed point
of $\sigma^{-1}$, that is, to $z$. The same is true for $y$. On the other points $x$ and $y$ are reflections of a regular
$(n-1)$-gon. Since $n-1$ is odd, each of them has exactly one fixed corner, so together with $z$ it has two fixed points and
$k-1$ cycles of length $2$. There are $n-1$ such pairs, and $Q_2(\sigma)=(n-1)\,q_{k-1}^2$.

Hence $Q_2(\sigma)<Q_2(\gamma)$ means $(n-1)q_{k-1}<nq_k$, that is, $(n-1)p<n(1-p)$, or $p<\frac n{2n-1}$. This is true for
$p=\frac12$. A permutation of type $(n-1,1)$ stands higher in the cycle lexicographic order than an $n$-cycle.
\end{proof}

At time $1$ part (a) of the conjecture fails for a simpler reason: a $3$-cycle cannot be reached in one step, but a product of two
disjoint transpositions can. At time $2$ every permutation can be reached. For $n=4$ and $p=1/2$ Fourier inversion gives $24Q_t=1-2^{1-t}$ for $3$-cycles, $1-3^{1-t}$ for $4$-cycles and larger values for the other types
($t\ge1$). So here $\sep(t)=2^{1-t}$ for all $t\ge1$, and not $3^{1-t}$ as in (b). For $n=6,8,10,12$ and $p=1/2$ an exact computation
shows that the $n$-cycles are least likely at all times $t\ge1$ except $t=2$, so the formula in (b) is right at all other times.

\section{Open questions}

(1) Is Theorem~\ref{thm:zero}(b) true for all $n$? For the $n$-cycles it would be enough that $C_{n-3}(\nu)\ge0$ for all partitions
$\nu$ of $n$. In \eqref{eq:chains} the terms with $r\le t+1$ are nonnegative, but there are longer chains. The computations suggest
more: if $\nu$ has $l$ parts and the derivative of $g$ of order $n-l$ is nonnegative, then the coefficient of $h_\nu$ in $g(D)h_1^n$
is nonnegative.

(2) For $n\ge12$ and $p^*_n\le p<\frac12$, are the $n$-cycles least likely at all times?

(3) From which time on does the cycle lexicographic order hold for $p=0$? The last failures that are listed at the end of
Section~\ref{sec:cyclelex} seem to grow faster than $n$.

(4) Is the formula in Conjecture~\ref{conj:inv}(b) true for all even $n\ge6$ and all $t\ge3$?

\section{Programs}

Two Python programs accompany this paper as ancillary files. They compute with whole numbers and fractions and share no code.
The program \file{verify.py} multiplies permutations. It tests all theorems for small $n$ and proves the statements on $n\le17$
at the end of Section~\ref{sec:cyclelex}. The program \file{second\_check.py} works with symmetric functions. It proves the
statements on $n\le11$ in Section~\ref{sec:small} and on $n\le12$ in Section~\ref{sec:involution}. For Theorem~\ref{thm:zero}(b) it
finds the coefficient of $h_\nu$ in $g(D)h_1^n$ for all functions $g$ at once: it is a sum $\sum_vR_\nu(v)g(v)$ over the values $v$ of
$c$, and the whole numbers $R_\nu(v)$ come from the partial fractions of $(D-x)^{-1}h_1^n$. The proofs of the other theorems do not
use the programs, and the quotients for $n\le18$ in the proof of Theorem~\ref{thm:cyclelex} can also be computed by hand.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}